\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,tabularx,array}
\usepackage[margin=2.7cm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem*{status}{Status}
\newcommand{\q}[1]{\guillemotleft\,#1\,\guillemotright}
\newcommand{\la}[1]{\emph{#1}}
\newcommand{\own}{\textsuperscript{(e)}}
\newcommand{\E}[1]{\href{https://scholarlycommons.pacific.edu/euler-works/#1/}{E#1}}
\newcommand{\sq}{\square}
\newcommand{\leancommit}{72583a8}
\newcommand{\lean}[2]{\href{https://github.com/Commutator-IO/EulerArchivesProofs/blob/\leancommit/Euler/#1.lean}{#2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title[Euler's open problems]{The open problems and conjectures in Euler's works,\\ and what became of them}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\thanks{ORCID 0009-0002-8304-0683. This text, the transcriptions it reads and the Lean proofs it cites were written by Claude (Anthropic) under the author's direction.}
\date{27 December 2026}
\subjclass[2020]{01A50; 11-03, 11D25, 11P05, 51-03}
\keywords{Euler, open problems, conjectures, idoneal numbers, figurate numbers, concordant forms, sums of powers, zeta function}

\begin{document}
\begin{abstract}
Euler often says in print that he cannot prove something, that a method is wanting, or that he leaves a question to others. We searched the transcriptions of 846 of his works for such places and list thirty-seven of them, with the page where each is asked and what has become of it. Most are settled, a good many by Euler himself or by Gauss. Ten of the statements he believed were wrong in whole or in part, among them the solution of equations by radicals, the impossibility of three biquadrates with a biquadrate for sum, the general case of the thirty-six officers, and four less familiar ones: a criterion for primes of the form $b^2-\alpha a^2$ (E279), a rule of B\'eguelin's for sums of figurate numbers which Euler says he had noted thirty years earlier (E558), a remark on knight's tours (E309), and a conjecture in his notebooks that every odd prime or its double is what is now called a congruent number (E806), which fails first at $73$. Eleven questions are still open in whole or in part, and five more, among them the completeness of the list of $65$ idoneal numbers and the nature of the values of zeta at odd integers, hang on machine-checked proofs announced at the end of 2026. One of the open ones, that five tetrahedral numbers suffice for every number, is contained in the rule of E558 and is usually credited to Pollock, around 1850. We also compare with modern results two tables Euler gives for problems he could not solve. His list of the $N\le100$ for which $A^2+B^2$ and $A^2+NB^2$ are both squares (E702) omits 47, 83 and 93 and wrongly includes 64 and 81. For thirty-three of the problems something is proved in Lean, most often a counterexample or a finite part, three times on the assumption of a classical theorem; the failure of the conjecture at $73$ is among them.
\end{abstract}
\maketitle

\section{The works and the method}

The Euler Archive gives scans of the original printings under their Enestr\"om numbers, the E of the references below. We worked from transcriptions of 846 of these works, and searched them for the words with which Euler marks a gap: \la{demonstratio adhuc desideratur}, \la{demonstrare non licuit}, \la{suspicor}, \la{coniectura}, \la{methodus certa}, \la{vires Analyseos superare}, \la{etiamnunc}, and their French and German equivalents. The passages found were read in context. We kept those where he states a mathematical claim without a proof, asks a question he does not answer, or sets a problem for others, and dropped routine omissions, questions of physics and astronomy, and steps he fills later in the same paper. Pages are those of the original printing.

The method has three limits. The transcriptions are machine readings that no one has checked in full against the scans, so a passage quoted here should be compared with the scan before it is used. A search by words misses a gap that Euler does not announce in these terms. And a few works are not transcribed, for want of a complete scan. Of the correspondence we had the letters with an Enestr\"om number of their own: those to and from Goldbach (E788), to Lagrange (E822) and to Johann~I Bernoulli (E863).

Four of the sources were printed long after Euler's death: the letters to Goldbach (E788, 1843), the unfinished treatise on numbers (E792, 1849), the letters to Lagrange, and the fragments that his editors took from his notebooks (E806, 1862). What stands there he did not himself publish. Some of the letters' slips may be the copyist's, and the notebook entries were often written down by an assistant whom the editors name, so the wording may not be his.

Each problem gives the place, how Euler frames the question, and its status with the references we checked. Arguments and computations of our own are marked \own; they are elementary, and none has been refereed. Some are also proved in Lean; the last column of the table at the end says which. The mark says that we made them and found no earlier source, not that none exists.

\section{Primes and quadratic forms}

\begin{problem}[\E{164}, pp.~151--169; \E{449}, p.~132; \E{552}, \S\S38--39, pp.~82--84; \E{557}, pp.~259, 275--276; \E{792}, pp.~544--545; \E{806}, pp.~178, 220]\label{p:rec}
Which primes divide the numbers $a^2\pm Nb^2$? For a given $N$ the answer depends only on the residue of the prime modulo $4N$, by rules that Euler lists.
\end{problem}
E164 gives fifty-nine theorems on the divisors of $pa^2\pm qb^2$, for particular coefficients, followed by general rules, without proof. In E552 he reduces the matter to four theorems \q{quorum demonstratio adhuc desideratur}, whose proof is still wanting. E449 asks for proofs of tables of the same kind, and E557 for a proof that a prime $2p+1$ of the form $8n\mp1$ divides $2^p-1$. E557 adds a statement he has \q{ex sola inductione}: if $4n+1$ is prime, every prime factor of the numbers $n-q^2-q$ is the residue of a square modulo $4n+1$. He sent it to Lagrange too, with its companion for primes $4n-1$ (\E{822}, pp.~583--584). The unfinished treatise E792 looks for the same proofs without reaching them. The notebooks (E806) have the rule that a residue $\pm r$ of $d$ is also one of every prime $4nr+d$, and a \q{theorema numericum profundissimae indaginis} that he derives from such rules: for positive integers $m,n,z$ the number $4mnz-m-n$ is never a square. He had printed this last one in E164 (p.~167), as a corollary of his rules, and sent it to Goldbach in 1743, as the statement that $4kmn-m-n$ is never a square (\E{788}, p.~260).

\begin{status}
Settled: the theorem that closes E552 is equivalent to the law of quadratic reciprocity, as Smith noted in 1859 \cite[Art.~16]{smith}, and Gauss proved the law in 1801 \cite{gauss}; on Euler's part in it see also \cite{edwards}. The statement of E557 follows from the law\own, because $4(n-q^2-q)=(4n+1)-(2q+1)^2$. So does the theorem on $4mnz-m-n$. If this were $y^2$, then $(4mz-1)(4nz-1)=4zy^2+1$, so $-z$ would be a square modulo $M=4mz-1$; but the Jacobi symbol $\bigl(\frac{-z}{M}\bigr)$ is $-1$, because $M\equiv-1$ modulo $4z$. Both arguments are carried out in Lean (\lean{NumberTheory/E557}{E557}, \lean{NumberTheory/E164}{E164}).
\end{status}

\begin{problem}[\E{256}, \S56, pp.~220--223; \E{272}, \S39, p.~128]\label{p:forms}
Are all primes $20n+1$ and $20n+9$ of the form $p^2+5q^2$, and so on for \q{many others of the same kind}?
\end{problem}
E256 lists eight such statements, beginning with $a^2+b^2$ and $2a^2+b^2$, of which he can prove only the first, with the case $4a^2+b^2$ contained in it. In E272 he has just proved that primes $6n+1$ are of the form $p^2+3q^2$, and says he can treat $8n+1$ and $p^2+2q^2$ but does not yet see how to prove the others.

\begin{status}
True for $p^2+5q^2$, by the genus theory of binary quadratic forms \cite{gauss, cox}. The \q{others} are more delicate: congruences modulo $4N$ decide which primes are $p^2+Nq^2$ exactly when each genus of discriminant $-4N$ contains one class, that is, when $N$ is one of the idoneal numbers of Problem~\ref{p:idoneal} \cite{cox}. All eight statements of E256 are of this good kind\own.
\end{status}

\begin{problem}[\E{279}, \S32, p.~30, and \S38, p.~39; \E{822}, pp.~572--573; \E{806}, pp.~157, 186]\label{p:pell}
Is every prime contained in the formulas $4\alpha n+r^2$ and $4\alpha n+r^2-\alpha$ of the form $b^2-\alpha a^2$?
\end{problem}
The question is \q{altioris indaginis}, of deeper research, but \q{affirmanda videtur}; at the end of the paper it is among the propositions \q{which we believe true, although we are not able to prove them}. Euler needs it to decide when $\alpha x^2+\gamma=y^2$ can be solved in integers.

\begin{status}
False, as Lagrange showed in his additions to Euler's \emph{Algebra} \cite{lagrangeadd}: for $\alpha=79$ the prime $101=316\cdot(-4)+38^2-79$ is of the form $4\alpha n+r^2-\alpha$, but $y^2-79x^2=101$ has no solution in integers. If fractions are allowed the rule is true, and equivalent to Gauss's principal genus theorem \cite{lemmermeyer}. There is a smaller case\own: for $\alpha=37$ the prime $3=148\cdot(-3)+22^2-37$ is of the same form, but $y^2-37x^2=3$ has no solution in integers. The forms of discriminant $148$ fall into three classes and a single genus, and the congruences see only the genus. Euler's own example, $\alpha=13$, is a case where they suffice. (Allowing negative primes, as he does, $\alpha=34$ fails already: $-47=136\cdot(-2)+15^2$.) In January 1770 Euler sent Lagrange a wider theorem, \q{de la plus grande importance}, whose proof was wanting: if $mx^2+ny^2$ takes a prime value $\alpha$, then every prime $\alpha q^2\pm4mnp$ is of the form $mx^2+ny^2$ (\E{822}, p.~573). He had printed a counterexample himself in 1761, as a warning against induction (\E{256}, pp.~222--223): $67=5\cdot3^2+22$, but the prime $947=67+2\cdot440$ is not of the form $5a^2+22b^2$. The wider theorem opens the fragments from his notebooks (E806, p.~157), with the remark that the proof is still wanting. A later page of the same notebook (p.~186) has it in a corrected form: if $4mnk+ma^2+nb^2$ is a prime $P$, then $mx^2+ny^2=P$ has a solution, in whole numbers or in fractions. His example is $233=7x^2+2y^2$, impossible in whole numbers and solved by $x=\frac53$, $y=\frac{31}3$. In this form it is true, at least when $P$ does not divide $mn$\own: the congruence settles the question at every prime but $P$, and the product formula for Hilbert's symbol settles it at $P$.

The letters to Goldbach go through the same correction earlier, for one sign and $m=1$. In 1743 Euler states that if $a^2+4n$ is a prime and $d$ divides $n$, the prime is of the form $dx^2+y^2$ (\E{788}, p.~264). In 1753 he has seen that this fails in whole numbers, as $89=1+4\cdot22$ is not $11x^2+y^2$, but holds in fractions, with $89=11(\frac52)^2+(\frac92)^2$ (pp.~605--606). That form is true, by the argument just given.
\end{status}

\begin{problem}[\E{708}, \S48, p.~46; \E{719}, pp.~50--51; \E{725}]\label{p:idoneal}
Are there exactly $65$ idoneal numbers, the last being $1848$?
\end{problem}
A number $N$ is idoneal if every odd number prime to $N$ that has a single representation $x^2+Ny^2$ (with $x,y\ge0$), and this one with $x$ and $y$ coprime, is a prime; Euler uses them to certify large primes. He finds $65$, goes on to $10000$ without meeting another (\E{715}), and calls it a remarkable paradox that a series given by a definite law should stop. In E725 he can prove only that $1$, $4$, $9$, $16$ and $25$ are the only squares among them, and hopes that the whole \q{fortasse hoc simili modo aliquando demonstrari poterit}.

\begin{status}
True if a recent proof stands. By Weinberger's argument at most two more numbers can exist \cite{weinberger, kani} (\q{at most one}, often repeated, is a mistake that Kani corrects), and none under the generalised Riemann hypothesis for Dirichlet $L$-functions. A proof of that hypothesis, written in Lean, was announced on 20 November 2026; independent checkers accept it \cite{sutherlandgrh}, but we know of no refereed account. Another idoneal number would have to exceed $7.75\cdot10^{19}$, according to the OEIS \cite[A000926]{oeis}, by the computations of Elsenhans, Kl\"uners and Nicolae \cite{ekn}.
\end{status}

\begin{problem}[\E{26}, p.~105; \E{134}; \E{283}, pp.~100--102; \E{369}, \S16, p.~78]\label{p:prime}
Find a prime larger than a given number.
\end{problem}
Fermat had proposed $2^{2^m}+1$, always prime as he thought; Euler's first paper on numbers refutes this with $641\mid 2^{32}+1$ and remarks that the problem therefore remains unsolved. Thirty years later it \q{adhuc vires ingenii humani superare videatur}, seems still beyond the powers of the human mind.

\begin{status}
Euclid's proof gives a procedure, so the question is one of labour. Whether a given number is prime can now be decided in polynomial time \cite{aks}; whether a prime above a given bound can be \emph{found} in polynomial time without recourse to chance is open: the best deterministic method known, Odlyzko's, takes about $N^{1/2}$ steps to find a prime near~$N$ \cite{polymath}.
\end{status}

\begin{problem}[\E{449}, \S39, p.~101; \E{554}, \S51, p.~154]\label{p:root}
Give a rule for the numbers $a$ whose powers leave all the residues modulo a prime $p$.
\end{problem}
These are the primitive roots. He knows no certain rule, \q{fateri cogor}, and gives instead a table by primes, starting at $p=3$.

\begin{status}
Gauss proved that they exist for every $p$ and gave a way of finding one by trial \cite{gauss}. No rule in Euler's sense is known. There is a deterministic method that always finds one, in about $p^{1/4}$ steps \cite{shparlinski}, and under the extended Riemann hypothesis the least primitive root is small enough to be reached quickly by trying $1,2,3,\dots$ \cite{shoup}; but no quick way is known even to recognise one when the factors of $p-1$ are not given. The converse question, for which primes a given $a$ is a primitive root, is Artin's conjecture of 1927 \cite{moree}. A preprint released by OpenAI in October 2026 claims its first part, that every integer other than $-1$ and the squares is a primitive root for infinitely many primes \cite{openai029}; it comes without a Lean proof, and we know of no refereed account.
\end{status}

\begin{problem}[\E{792}, \S\S406--411, pp.~551--552, and \S\S457--458, p.~557]\label{p:cubic}
Is $2$ the residue of a cube modulo a prime $6q+1$ exactly when the prime is of the form $27p^2+q^2$, and the residue of a biquadrate modulo a prime $4q+1$ exactly when the prime is of the form $64p^2+q^2$?
\end{problem}
He reads both rules off lists of primes, with similar ones for the residues $3$, $5$ and $6$ of cubes and, in the margin, for $7$ and $10$ and for the residues $3$ and $5$ of biquadrates. Of the first he says that he cannot yet confirm it by a proof, of the others for cubes that their truth \q{tantum conjecturae innititur}, rests on conjecture alone.

\begin{status}
True for $2$: both rules are proved in \cite[\S4]{cox}, by cubic and biquadratic reciprocity, and are consequences of theorems of Gauss and Eisenstein. The rules for $3$, $5$ and $6$ and cubes, and for $3$ and $5$ and biquadrates, agree with the true residues for all primes below $20000$\own. The marginal note for $7$ says what the prime \q{debet esse}, must be, and as a necessary condition it holds for all primes below $3000$\own. It is not sufficient: $13=3\cdot2^2+1^2$ satisfies it, because $4\cdot2-1=7$, but the cubes leave only $1$, $5$, $8$ and $12$ modulo $13$.
\end{status}

\section{Sums of squares, figurate numbers and powers}

\begin{problem}[\E{394}, \S\S23--25, pp.~184--185; \E{445}, pp.~68--69; \E{566}; \E{586}]\label{p:poly}
Prove Fermat's assertion that every number is a sum of three triangular numbers, five pentagonal numbers, six hexagonal numbers, and so on.
\end{problem}
Fermat's proofs were lost, and Euler comes back to the loss for thirty years. After Lagrange had proved the case of four squares, he gave a shorter proof (E445), and noted that it says nothing about the other cases. His idea in E394 and E586 is to show that the cube of $1+x+x^3+x^6+x^{10}+\cdots$ contains every power of~$x$.

\begin{status}
Settled: triangular numbers by Gauss in 1801 \cite{gauss}, the general case by Cauchy \cite{nathanson}.
\end{status}

\begin{problem}[\E{558}, pp.~296--297 and \S10, p.~303]\label{p:figurate}
Let the $k$-th term of a series be
\[1,\quad \frac{n+a}{1},\quad \frac{(n+1)(n+2a)}{1\cdot2},\quad \frac{(n+1)(n+2)(n+3a)}{1\cdot2\cdot3},\ \dots\]
Is every number a sum of at most $\Theta=a+2n-2$ of its terms?
\end{problem}
For $n=2$ these are the polygonal numbers and the rule is Fermat's. For larger $n$ they are the pyramidal and higher figurate numbers. Euler takes the rule from Nicolas de B\'eguelin of the Berlin Academy, who admitted that he had no proof. Euler thinks nothing of B\'eguelin's appeal to the principle of sufficient reason, but believes the rule, and adds that the same theorem stands in his own notebooks \q{iam ante triginta et plures annos}, more than thirty years before.

\begin{status}
False in general, open in the first case; the values not otherwise credited are ours\own. For $n=3$, $a=3$ the series is $1,6,18,40,75,\dots$ and the rule gives $7$, but $35$ needs eight terms: $35=18+6+6+5\cdot1$, and no choice does better. (That these numbers, the pentagonal pyramids, are an exception was already noted in 2017 \cite[A282173]{oeis}.) For $a=1$ it fails at $n=4$ ($1,5,15,35,70,\dots$: $64$ needs eight terms, not seven), as B\'eguelin had himself remarked in 1774 according to Dickson \cite[pp.~13--15]{dickson}; it fails also at $n=5$ ($220$ needs ten, not nine) and at $n=6$ ($167$ needs twelve, not eleven). For $n=4$, $5$, $6$ the true numbers are thought to be $8$, $10$ and $13$ \cite[A356037]{oeis}. For $n=3$ and $a=1$ the terms are the tetrahedral numbers $1,4,10,20,35,\dots$ and the rule says that five suffice. This is the conjecture now named after Pollock, who published it around 1850 \cite{pollock}; it is open, and only $241$ numbers, the largest $343867$, are known to need five \cite{salzer, mwpollock}. We found no failure of the rule for $n=3$, $a=2,4$ up to $3\cdot10^5$ and $a=5,6$ up to $10^5$. Dickson \cite{dickson} refers from B\'eguelin's rule to Pollock and back, but does not say that the rule contains Pollock's tetrahedral case, and we have not seen that case credited to B\'eguelin or Euler.
\end{status}

\begin{problem}[\E{566}, \S\S3--5, pp.~40--42]\label{p:gold}
Is every number $4n+2$ a sum of two primes of the form $4n+1$, when $1$ is counted among them?
\end{problem}
A yes would give another proof of the four-square theorem, since such primes are sums of two squares. Euler checks the numbers up to $110$, declines to rely on it, and adds: \q{etiamsi fortasse certum sit et aliquando rigida demonstratione confirmari queat}, though it may be certain and may one day be confirmed by a rigorous proof.

\begin{status}
Open; it is a form of Goldbach's conjecture with primes in a progression, studied by Martin \cite{martin}, who does not mention Euler. Martin checked it up to $10^8$. In that range $1$ is needed only for $2$, $6$, $14$, $38$ and $62$, a list that the OEIS conjectures to be complete \cite[A071636]{oeis}. (The introduction of the arXiv version of \cite{martin} has $18$ in place of $38$, but $18=5+13$.)
\end{status}

\begin{problem}[\E{566}, \S\S6--8, pp.~45--46]\label{p:eight}
Is every number $8n+3$ the sum of an odd square and the double of a prime $4n+1$, when $1$ is counted among them?
\end{problem}
This time a yes would give Fermat's three triangular numbers. Euler checks up to $187$. As the number grows there are more squares to try, which speaks for it; but $67$, $99$, $139$ and $163$ have only one decomposition each, and he ends: \q{ei non confidamus}, let us not trust it.

\begin{status}
Open as far as we know. P\'olya discusses the conjecture as an example of plausible reasoning \cite{polya}, and Mazur, who returns to it, calls it neither proven nor disproven \cite{mazur}. Vantieghem searched the numbers $8n+3$ with $n\le10^9$ and reports no exception \cite{puzzles}; up to $2\cdot10^7$ only $3=1+2\cdot1$ needs the unit\own.
\end{status}

\begin{problem}[\E{788}, p.~135]\label{p:goldbach}
Is every even number a sum of two primes?
\end{problem}
Goldbach had written on 7 June 1742 that every number greater than $1$ seems to be a sum of three primes (p.~127, note), counting $1$ as a prime. Euler answers with the statement for two primes, which he says Goldbach had once communicated to him, and shows that the other follows. He holds it for \q{ein ganz gewisses theorema}, a quite certain theorem, although he cannot prove it.

\begin{status}
Open. It has been verified up to $4\cdot10^{18}$ \cite{oliveira}.
\end{status}

\begin{problem}[\E{788}, pp.~450, 594--597]\label{p:stern}
Is every odd number $2a^2+p$, with $p$ a prime? Is every number $8n+7$ of the form $(8m+3)(2q+1)^2+4(2p+1)^2$, with $8m+3$ a prime?
\end{problem}
The first is Goldbach's, of 1752. Euler verifies it below $1000$, notices that even large numbers may have a single decomposition, and believes it \q{ungeacht ich nicht darauf schw\"oren wollte}, though he would not swear to it. The second is Euler's own guess of 1748; it would give the theorem of four squares.

\begin{status}
Both false. Stern and his students found in 1856 that $5777$ and $5993$ are not of the form $2a^2+p$; no other exception is known \cite{hodges}. The second fails for $191$: $191-4=11\cdot17$, $191-36=5\cdot31$ and $191-100=7\cdot13$. It is the only exception below $2\cdot10^7$\own. In his answer of December 1752 Euler gives $959$ as an odd composite number that is not $2^\alpha+p$; he had overlooked $905$\own.
\end{status}

\begin{problem}[\E{272}, \S39, p.~127; \E{716}, \S2, p.~46; \E{806}, p.~242]\label{p:fermat}
Prove that $a^n+b^n=c^n$ is impossible for every $n>2$.
\end{problem}
In 1763 he does not see how his proof for cubes can be extended to higher powers. In 1778 he still finds that no geometer has penetrated \q{in hoc numerorum mysterium}.

\begin{status}
Settled by Wiles in 1995 \cite{wiles}. In the notebooks Euler reduces the question to prime $n$, and adds that $a+b$, $c-a$ and $c-b$ must be $n$-th powers. For coprime $a$, $b$, $c$ this leaves out a case: if the prime $n$ divides $c$, then $a+b$ is never an $n$-th power, and likewise for the other two\own.
\end{status}

\begin{problem}[\E{428}, \S1, p.~64; \E{716}, \S3, p.~46]\label{p:powers}
Show that a sum of fewer than $n$ $n$-th powers is never an $n$-th power: no $a^4+b^4+c^4=d^4$, no $a^5+b^5+c^5+d^5=e^5$, no $a^6+\cdots+e^6=f^6$, and so on.
\end{problem}
E716 reports it as the view of many eminent geometers; for biquadrates it is \q{certum}, for higher powers \q{affirmari posse videtur}, and a proof would greatly advance the science. Euler also notes that nobody has yet found four biquadrates whose sum is a biquadrate, and that the claim must not be extended to differences, since $a^4+b^4=c^4+d^4$ has solutions, which he found himself.

\begin{status}
False for $n=5$, by $27^5+84^5+110^5+133^5=144^5$ \cite{lander}, and for $n=4$, by Elkies \cite{elkies}; the smallest solution, found by Frye \cite{frye}, is
\[95800^4+217519^4+414560^4=422481^4.\]
No counterexample is known for $n\ge6$, where the question is open. The four biquadrates exist: $30^4+120^4+272^4+315^4=353^4$  (Norrie, 1911, after \cite[p.~xvii]{dickson}). The identities for biquadrates are checked in Lean (\lean{NumberTheory/E776}{E776}).
\end{status}

\section{Diophantine equations}

\begin{problem}[\E{683}, \S4, p.~5]\label{p:nagell}
Find a method that yields a priori the $x$ for which $x^2+7$ is a power of~$2$.
\end{problem}
He has $3$, $5$ and $11$, then nothing until $181$, where $181^2+7=2^{15}$. In \S17 (p.~14) he thinks it safe to say that there are no others, on heuristic grounds.

\begin{status}
Settled: Nagell proved in 1948 that $x=1,3,5,11,181$ are all \cite{nagell}. The question is usually dated from Ramanujan, 1913.
\end{status}

\begin{problem}[\E{696}, \S19, pp.~39--40; \E{755}, pp.~17--19]\label{p:quartic}
Find a method that gives all integers $k$ for which $x^4+kx^2y^2+y^4$ can be made a square with $xy\ne0$; equivalently, all integers of the form $(n^2-4)z^2\pm n$ with $n$ and $z$ rational.
\end{problem}
A complete solution \q{etiamnunc plane vires Analyseos superare videtur}. E696 gives two tables of the values found up to $100$, positive and negative; E755, five years later, adds a few positive values, one of them, $60$, \q{praeter omnem expectationem}, beyond all expectation, and does not dare to say that he has them all (\S\S17--19, p.~17). For the negative values it gives a table up to $200$ which he does call complete (\S22, p.~19).

\begin{status}
Each $k$ can be decided in practice; whether there is a general method depends on a recent proof. The equation has the solutions wanted when a certain elliptic curve has positive rank, apart from a few values such as $k=7$ with $x=y$. The procedures in use for the rank are not proved to end in every case. They can be, if the rank is the order of vanishing of the $L$-function at $1$ (the weak form of the Birch and Swinnerton-Dyer conjecture): the search for points gives lower bounds, the numerical computation of derivatives upper bounds, and the two must meet \cite[Prop.~1.3]{stein}. A Lean proof of that statement over~$\mathbf Q$ was released by OpenAI in December 2026 and accepted by independent checkers \cite{sutherlandbsd}; it has not been refereed. For $0<k<100$ the question was settled by Brown \cite{brown}, who found that Euler had missed $k=85$; Bremner and Jones \cite{bremner} went up to $|k|=3000$ under the conjectures then open. They count $22$ values missing from the negative table of E755, among them $-80$, $-85$ and $-99$. The original printing lacks at least $29$\own: six more were supplied in the \emph{Opera Omnia}, which they cite, and their own table of solutions for $|k|\le200$ omits $k=-143$, for which $86785^4-143\cdot86785^2\cdot5544^2+5544^4=4860365089^2$. Ehlers corrects both papers in the notes to his translations \cite{ehlersa, ehlersb}. We recomputed the ranks for $|k|\le100$ and compared them with E696\own. Its positive table lacks exactly $60$, $85$ and $99$, of which E755 supplies $60$ and $99$. Its negative table lacks eleven values, of which E755 supplies all but the three just named; for instance $24^4-15\cdot24^2\cdot95^2+95^4=1951^2$. No value in the two tables of E696 is wrong, but four of the ratios $x:y$ printed with them, for $14$, $48$, $78$ and $-28$, do not give squares, as Ehlers notes.
\end{status}

\begin{problem}[\E{702}, \S\S1, 32, pp.~78--92]\label{p:conc}
For which integers $N$ can $A^2+B^2$ and $A^2+NB^2$ both be squares, with $AB\neq0$?
\end{problem}
The title calls it a new kind of question for which a certain method is still wanting. Euler lists $42$ values up to $100$, says that the others \q{exclusi sunt putandi}, are to be thought excluded, and sees no criterion that separates the two classes.

\begin{status}
The position is that of Problem~\ref{p:quartic}: for $N\neq0,1$ it asks whether the curve $y^2=x(x+1)(x+N)$ has positive rank, except for the possible torsion solutions \cite{ono}. Up to $100$ the ranks can be computed\own, and Euler's list needs five corrections. It omits $47$, $83$ and $93$:
\begin{align*}
14663^2+111384^2&=112345^2, & 14663^2+47\cdot111384^2&=763751^2,\\
2873161^2+2401080^2&=3744361^2, & 2873161^2+83\cdot2401080^2&=22062761^2,\\
37961^2+3120^2&=38089^2, & 37961^2+93\cdot3120^2&=48439^2.
\end{align*}
It includes $64$ and $81$, for which the rank is $0$; an elementary descent, in Lean, excludes both (\lean{NumberTheory/E702}{E702}). Both come from his formulas $2r^2-8$ and $2r^2+9$ with $r=6$ (\S21, p.~87), where they give the solution $A=0$ that he had excluded in \S2: $B^2$ and $NB^2$ are squares whenever $N$ is. The correct number is $43$. The first two identities, with a similar one for $53$, which Euler has, are given in \cite{mwconc} as missing from a table of 1857; that table has $93$ and neither $64$ nor $81$. The correct list is known \cite[A306929]{oeis}; we have not seen it compared with Euler's.
\end{status}

\begin{problem}[\E{806}, p.~251]\label{p:congruent}
Write $xy(x^2-y^2)=A^2F$ with $F$ free of square factors. Does every odd prime, or its double, occur among the numbers $F$?
\end{problem}
The numbers $F$ are now called congruent: they are the areas, up to squares, of the right-angled triangles with rational sides. Under the heading \q{Conjectura} the notebook says that all primes seem to occur, either themselves or their doubles or sometimes both, except $2$, and gives an example for each prime up to $31$.

\begin{status}
False: neither $73$ nor $146$ is congruent. A congruent number satisfies the equality of Tunnell's criterion between two counts of representations \cite{tunnell}; this half of the criterion is a theorem, and the equality fails for $73$ and for $146$\own. A descent on the curves $y^2=x^3-F^2x$ also gives rank $0$ in both cases\own, and an elementary descent on Euler's own equation is written out in Lean (\lean{NumberTheory/E806}{E806}). The other exceptions below $250$ are $89$, $233$ and $241$; the criterion rules them out in the same way, and for every other odd prime below $250$ the rank is positive for the prime or its double\own. All the exceptions are of the form $8n+1$, since the conjecture is true for the other odd primes \cite{monsky}. Dickson summarises this very page of the notebooks, for its three triangles of equal area, and does not mention the conjecture \cite[p.~173]{dickson}; we have not seen it discussed elsewhere.
\end{status}

\section{Divisor sums and partitions}

\begin{problem}[\E{798}, \S8, p.~88; \E{792}, \S108, p.~514]\label{p:odd}
Is there an odd perfect number?
\end{problem}
\q{Difficillima est quaestio}: nobody has found one, and nobody has shown that there is none. He proves that one would have the form $(4m+1)^{4n+1}x^2$ with $4m+1$ prime.

\begin{status}
Open. An odd perfect number exceeds $10^{1500}$ \cite{ochem}.
\end{status}

\begin{problem}[\E{100}, p.~267; \E{152}, p.~38]\label{p:amicable}
Are there infinitely many pairs of amicable numbers? Is there a pair without a common factor?
\end{problem}
There is \q{no doubt} of it, he writes, in the paper in which he gives thirty pairs, three of them known before. The long memoir E152 raises the second question, \q{non constat}, and also asks whether the common part can carry different powers of the same prime in the two numbers.

\begin{status}
Both open \cite{pomerance, hagis}. The last point is settled by the small pair $1184=2^5\cdot37$ and $1210=2\cdot5\cdot11^2$, which Euler does not have.
\end{status}

\begin{problem}[\E{158}, \S36, p.~93; \E{175}; \E{243}, \S\S15--18, pp.~68--70]\label{p:penta}
Prove that
\[(1-x)(1-x^2)(1-x^3)\cdots=1-x-x^2+x^5+x^7-x^{12}-x^{15}+\cdots,\]
and with it the law by which each sum of divisors is found from the preceding ones.
\end{problem}
He is certain of the law and cannot prove it; in E175 he presents it as an example of a truth known by induction alone, after the remark that the order of the primes is a mystery the human mind will never penetrate.

\begin{status}
Settled by Euler: in \E{244}, printed in the same volume as E243, and again in \E{541} \cite{andrews}.
\end{status}

\section{Series and constants}

\begin{problem}[\E{352}, \S\S10--11, p.~94; \S20, pp.~105--106; \E{432}, \S\S2--4]\label{p:func}
For every exponent $n$,
\[\frac{1-2^{n-1}+3^{n-1}-4^{n-1}+\cdots}{1-2^{-n}+3^{-n}-4^{-n}+\cdots}
=-\frac{1\cdot2\cdots(n-1)\,(2^n-1)}{(2^{n-1}-1)\,\pi^n}\cos\frac{n\pi}2,\]
and there is a similar law for $1-3^{n-1}+5^{n-1}-\cdots$.
\end{problem}
\q{Je hazarderai la conjecture suivante}, he writes of the first; it will seem bold, but he checks it for integers and for $n=\frac12$. The second he offers to those who will look for \q{une démonstration parfaite}.

\begin{status}
Settled. With the divergent series summed by Abel's method, as Euler does, the first is the functional equation of the zeta function, proved by Riemann in 1859 \cite{riemann, ayoub}; the second is that of the Dirichlet series $1-3^{-s}+5^{-s}-\cdots$.
\end{status}

\begin{problem}[\E{352}, \S17, pp.~101--102; \E{212}, p.~805]\label{p:odd-zeta}
Find the sums $1+2^{-n}+3^{-n}+\cdots$ for $n$ odd.
\end{problem}
For even $n$ the sum is a rational multiple of $\pi^n$. For odd $n$ his efforts have been useless so far, and he holds it certain that the sums do not depend on $\pi^n$ in the same way.

\begin{status}
Settled, if a recent proof stands. In December 2026 OpenAI released Lean proofs that $\pi$, $\zeta(3)$, $\zeta(5)$, \dots\ are algebraically independent over the algebraic numbers \cite{openai382}. Then no $\zeta(n)$ with $n$ odd is a rational, or even algebraic, multiple of $\pi^n$, which is what Euler held certain. We know of no independent check of these files and no refereed account; we read the description of what the Lean statements say, not the preprints that go with them. Before that, Ap\'ery had proved $\zeta(3)$ irrational \cite{apery}, at least one of $\zeta(5)$, $\zeta(7)$, $\zeta(9)$, $\zeta(11)$ was known to be irrational \cite{zudilin}, and infinitely many of the values, by a theorem of Rivoal \cite{rivoal}, with a better lower bound on their number in \cite{fischler}; whether $\zeta(3)/\pi^3$ is irrational was open.
\end{status}

\begin{problem}[\E{477}, \S17, p.~160, and \S\S33--38, pp.~179--186]\label{p:double}
Express the sums
\[S(m,n)=\sum_{k\ge1}\frac1{k^m}\Bigl(1+\frac1{2^n}+\cdots+\frac1{k^n}\Bigr)\]
by the simple sums $\zeta(j)=1+2^{-j}+3^{-j}+\cdots$.
\end{problem}
The question comes from his letters with Goldbach. For $m+n$ odd he works out tables up to $m+n=13$ and draws from them, by induction, a rule for all cases. For $m+n$ even he has the cases $m=n$ and $n=1$, and all cases only when the total is $4$ or $6$. At $8$ they give
\[2S(5,3)+5S(6,2)=10\,\zeta(3)\zeta(5)-\tfrac92\,\zeta(4)^2\]
and cannot separate the two sums; but he ends with \q{nullum est dubium}: there is no doubt that other methods exist by which the even cases can be summed.

\begin{status}
For $m+n$ odd, true: proved in 1995 by Borwein, Borwein and Girgensohn, who say that Euler found it by extrapolation \cite{borweins}. For $m+n$ even, Euler's confidence was misplaced, if the same recent proof stands. Among the statements proved in Lean in \cite{openai382} is Zagier's dimension formula: the multiple zeta values of weight $8$ span a space of dimension $4$ over $\mathbb Q$. Write $\zeta(5,3)=\sum_{k>j\ge1}k^{-5}j^{-3}$, so that $S(5,3)=\zeta(5,3)+\zeta(8)$. Every multiple zeta value of weight $8$ is a rational combination of $\zeta(8)$, $\zeta(3)\zeta(5)$, $\zeta(2)\zeta(3)^2$ and $\zeta(5,3)$, a reduction proved by the double shuffle relations \cite[App.~A, (A.7)]{bbv}. With the dimension $4$ these four are linearly independent, and $S(5,3)$ is not a rational combination of products of values $\zeta(j)$\own: the products of total $8$ are rational multiples of $\zeta(8)$, of $\zeta(3)\zeta(5)$ and of $\zeta(2)\zeta(3)^2$. By Euler's relation above, $S(6,2)$ is not one either, nor, since $S(m,n)+S(n,m)=\zeta(m)\zeta(n)+\zeta(m+n)$, are $S(3,5)$ and $S(2,6)$. We have not written the argument out for larger totals. For totals $8$, $10$ and $12$ we had looked for a linear relation with integer coefficients between $S(m,n)$ and the products of values $\zeta(j)$ of the same total, working with $120$ digits\own. We found one in the two cases that Euler has, $m=n$ and $n=1$, and in no other case any with coefficients below $10^{10}$. Bailey, Borwein and Girgensohn had made the same search in 1994 for the smaller exponent $2$ or $3$ and totals $8$ and $10$, with much larger bounds \cite[p.~28]{bbg}.
\end{status}

\begin{problem}[\E{583}, \S\S1--2, pp.~45--47]\label{p:gamma}
Is the constant $C=0.5772156649\ldots$, the limit of $1+\frac12+\cdots+\frac1x-\log x$, the logarithm of some notable number?
\end{problem}
He had not been able to reduce it to any known measure, and computes $N=e^C\approx1.78107$ so that someone may recognise it.

\begin{status}
Open: it is not known whether $C$ is irrational \cite{lagarias}.
\end{status}

\begin{problem}[\E{565}, \S2, p.~32]\label{p:lambert}
What kind of number is $1+\frac13+\frac17+\frac1{15}+\frac1{31}+\cdots$?
\end{problem}
He says it is easily understood to be neither rational nor an irrational of algebra, and that it is \q{satis certum} that neither logarithms nor circular arcs express it.

\begin{status}
Irrational: Erd\H{o}s \cite{erdos}, and Borwein for a wider class \cite{borwein}. Our Lean file proves it for $\sum1/(Q^n-1)$ with any integer $Q\ge2$, by rational approximations. We found no proof that it is transcendental, as Euler states. In \S5 he says that no finite equation, even with integrals, can be given for the curve $y=1+x+x^3+x^6+\cdots$. The series is a theta series, and Jacobi's theory gives $x$ and $y$ together through complete elliptic integrals of a parameter; whether this is an equation in Euler's sense is a matter of definition.
\end{status}

\begin{problem}[\E{101}, \S105, pp.~74--75]\label{p:gelfond}
If $a$ and $b$ are rational and $b$ is not a power of $a$, the logarithm of $b$ to the base $a$ is not an irrational number either: $a^{\sqrt n}=b$ is impossible.
\end{problem}
He says only \q{id quod fieri nequit}, this cannot be, and concludes that such logarithms are rightly called transcendental. ($b$ must not be a rational power of $a$, and $n$ must not be a square.)

\begin{status}
True, by the theorem of Gelfond and Schneider of 1934, which answered Hilbert's seventh problem: $a^{\beta}$ is transcendental when $a\ne0,1$ is algebraic and $\beta$ algebraic and irrational \cite{baker}.
\end{status}

\begin{problem}[\E{102}, p.~320; also p.~295]\label{p:quadrature}
Is the quadrature of the circle impossible?
\end{problem}
The last sentence of the \emph{Introductio} says that no reason is known that would prove a quadrature impossible, and recommends the method of its last chapter to whoever looks for one.

\begin{status}
Settled: $\pi$ is transcendental, by Lindemann \cite{lindemann}, so no construction with ruler and compass exists.
\end{status}

\section{Algebra and analysis}

\begin{problem}[\E{30}, \S\S7--9; \E{282}, \S3, pp.~71--72; \E{395}, pp.~208--214; \E{644}, \S14, p.~33]\label{p:radicals}
Every equation of degree $n$ without its second term has a resolvent of degree $n-1$, and its roots are sums of $n-1$ radicals of order $n$ of the roots of the resolvent.
\end{problem}
He conjectures this in E30 from the degrees $2$, $3$ and $4$, and some thirty years later does not doubt it, \q{neque etiam nunc dubito}; the difficulty he sees lies in the elimination.

\begin{status}
False from degree $5$ on, since the general equation is not solvable by radicals \cite{abel}. A single equation shows it\own: no root of $x^5=4x-2$ is a sum of four fifth roots of the roots of an equation of degree four with rational coefficients, because those are all expressible by radicals and the roots of $x^5=4x-2$ are not.
\end{status}

\begin{problem}[\E{590}, \S8, pp.~81--82]\label{p:fta}
Theorem I: every imaginary quantity, wherever it arises, is of the form $a+bi$.
\end{problem}
This is the first of three \q{analytical theorems whose proof is still wanting}, the title of the paper. He finds d'Alembert's proof insufficient, because it argues on infinitely small arcs of a curve.

\begin{status}
For roots of polynomials this is the fundamental theorem of algebra, on which Euler had worked himself \cite{dunham}; the first proofs generally accepted are those of the early nineteenth century. For every quantity of analysis the statement has no exact sense.
\end{status}

\begin{problem}[\E{590}, \S9, p.~82]\label{p:circle}
Theorem II: no algebraic curve but the circle has all its arcs equal to arcs of a circle.
\end{problem}

\begin{status}
False, and withdrawn by Euler: in \E{783}, presented in 1781, he gives infinitely many such curves, \q{sententiam igitur meam hic solenniter retractans}. The papers appeared in the wrong order of thought, the theorem in 1785 and the retraction in 1830.
\end{status}

\begin{problem}[\E{590}, \S18, p.~88]\label{p:log}
Theorem III: no algebraic curve has arcs simply expressible by logarithms.
\end{problem}

\begin{status}
False: All\'egret gave algebraic curves with logarithmic arcs in 1873 and noted that this goes against Euler's assertion \cite[pp.~154--155, 183--184]{allegret}.
\end{status}

\section{Geometry and combinatorics}

\begin{problem}[\E{230}, \S33, p.~119, and \S65, pp.~139--140]\label{p:poly3}
Prove that in every solid bounded by planes the number of vertices and the number of faces together exceed the number of edges by two.
\end{problem}
He verifies it on the usual kinds of solids, admits he has no firm proof, and publishes the elements of the subject so that others may be moved to look for one.

\begin{status}
Settled for convex solids. Euler gave a proof in the next paper, \E{231}, by cutting off vertices one at a time; it has a gap, analysed in \cite{francese}, where a repair is discussed. The first complete proof usually cited is Legendre's of 1794. The formula is proved in Lean for every convex solid, by parallel sections and induction on the dimension; an earlier Lean proof, by arrangements of planes, is in the project \href{https://github.com/tangentproofs/eulers-gem}{Euler's Gem}. It fails for a square frame with mitred corners, which has $16$ vertices, $16$ faces and $32$ edges.
\end{status}

\begin{problem}[\E{423}, \S\S13--14, pp.~164--165, and \S19, p.~169]\label{p:lunes}
If a lune can be squared with ruler and compass, must the angles of its two arcs be commensurable? Can two constructible angles be to one another as $1:\sqrt2$? Are there squarable lunes other than the five he finds?
\end{problem}
In the usual treatment the angles are taken commensurable, but \q{nondum autem est demonstratum} that nothing else can occur; and whether there are more than five lunes he leaves in doubt.

\begin{status}
Settled. The ratio of two constructible angles is rational or transcendental: if $\theta$ is constructible, $e^{i\theta}$ is algebraic, and for an irrational algebraic $\beta$ the number $e^{i\beta\theta}=(e^{i\theta})^{\beta}$ is transcendental by the theorem of Gelfond and Schneider \cite{baker}, so $\beta\theta$ is not constructible. The ratio $1:\sqrt2$ is therefore impossible. That the angles must be commensurable was proved by Girstmair \cite{girstmair}: Landau had shown in 1902--03 that an algebraic ratio of the angles forces the two sectors to be equal, the theorem of Gelfond and Schneider then makes the ratio rational, and Baker's theorem \cite{baker} removes the assumption that it is algebraic. That there are only five lunes with commensurable angles was proved by Chebotar\"ev when the two numbers in the ratio are odd, and by Dorodnov in the remaining cases \cite{chebotarev, dorodnov}; we have consulted neither paper. The two results together answer Euler's last question. We have proved in Lean that the five lunes exist with the values he prints and, on the assumption of the theorem of Gelfond and Schneider, that the ratio $1:\sqrt2$ is impossible and that the angles are commensurable if the two sectors are equal.
\end{status}

\begin{problem}[\E{309}, \S42, p.~336]\label{p:knight}
On a board three squares wide, can the knight visit every square and return to its starting point?
\end{problem}
Euler says that with length $5$ or $6$ no tour exists, and that with length $7$ or more tours exist, \q{pourtant sans rentrer}, but never closed ones. He gives no proof.

\begin{status}
False, as Bergholt showed in 1917 with closed tours on boards of $3\times10$ and $3\times12$ \cite{jelliss, knuth}. Here is one for $3\times10$:
\[\begin{array}{*{10}{r}}
1&28&25&18&5&20&23&14&11&8\\
26&17&30&3&24&15&6&9&22&13\\
29&2&27&16&19&4&21&12&7&10
\end{array}\]
Schwenk determined all rectangular boards with a closed tour in 1991 (his theorem is quoted here from later papers); for width $3$ they are those of even length at least $10$ \cite{schwenk}.
\end{status}

\begin{problem}[\E{530}, \S1, pp.~85--86; \S\S140--144, pp.~222--227]\label{p:officers}
Thirty-six officers, of six ranks and from six regiments, cannot be placed in a square so that each row and each column has every rank and every regiment. Nor can $n^2$ officers for $n=10$, $14$, or any other $n=4k+2$.
\end{problem}
At the start he says that the case of thirty-six is \q{absolument impossible}, though no rigorous proof can be given. After examining a great many squares he \q{did not hesitate to conclude} that the same holds for all $n=4k+2$. At the end he leaves it to geometers to complete the enumeration of the squares.

\begin{status}
True for $n=6$, by Tarry's enumeration \cite{tarry}; a short proof is in \cite{stinson}. False for every larger $n=4k+2$, by Bose, Shrikhande and Parker \cite{bose}. The number of Latin squares is known up to $n=11$ \cite{mckay}.
\end{status}

\section{Questions he answered himself}

Several gaps announced in one paper are filled in another. Fermat's little theorem is stated without proof in \E{26}, where Euler has no proof but is \q{certissimus} of its truth, and proved in \E{54}; the other theorems of E26 follow from it and from later work, and all are proved in Lean (\lean{NumberTheory/E054}{E54}, \lean{NumberTheory/E026}{E26}). In \E{242} (\S100, p.~58) he proves that every number is a sum of four squares, fractions allowed, and has nowhere found a proof that whole squares then suffice; Lagrange proved the theorem for whole numbers, and Euler simplified the proof in \E{445}. The theorem that primes $4n+1$ are sums of two squares is missing from \E{228} and proved in \E{241}. A converse on power residues, wanting in \E{134} (\S69, p.~46), is proved in \E{262}. In 1754 the \la{Nova acta eruditorum} carried a problem and a theorem on elliptic arcs to which \q{the geometers are invited} (\E{211}); nobody answered, and Euler published the solutions in \E{264}. In \E{407} (p.~76) he says of nine numbers in a square that the six conditions of orthogonality for the columns imply those for the rows, a theorem he thinks very hard to prove unless the problem is solved first. It is now a line of linear algebra: if ${}^tMM=1$, then $M{}^tM=1$. In \E{53} he states that a walk over the bridges exists when at most two regions have an odd number of them, and leaves the existence without proof; Hierholzer supplied one in 1873 \cite{hierholzer}.

\section{Summary}

In the table, \q{true} and \q{false} refer to what Euler believed or was inclined to believe. The last column says what is proved in Lean in the public repository \cite{lean}, with a link to the file, at a fixed commit. It covers no more than its words say: a table or a counterexample is not a proof of the theorem that settled the question. Where Mathlib \cite{mathlib} has the theorem (four squares, the product of Problem~\ref{p:penta}), or the library lean-pool (Problem~\ref{p:nagell}), the file only applies it.

\begin{center}\small
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
& Question & Source & Today & In Lean\\
\midrule
\ref{p:rec} & Prime divisors of $a^2\pm Nb^2$ & E164, E552, E557 & true, Gauss 1801 & \lean{NumberTheory/E557}{E557}, \lean{NumberTheory/E164}{E164}: both corollaries\\
\ref{p:forms} & Primes $20n+1$, $20n+9$ are $p^2+5q^2$ & E256, E272 & true & \lean{NumberTheory/E256Theorems}{E256}: the eight statements, and $60n+23$\\
\ref{p:pell} & Primes of the form $b^2-\alpha a^2$ & E279, E822 & false, Lagrange & \lean{NumberTheory/E279}{E279}: $37$, $79$, $34$; \lean{NumberTheory/E256}{E256}: $947$; \lean{NumberTheory/E788}{E788}: $89$\\
\ref{p:idoneal} & Exactly $65$ idoneal numbers & E708, E719 & true, if the 2026 proof of GRH stands & \lean{NumberTheory/E708Table}{E708}: the $65$ up to $10000$\\
\ref{p:prime} & Find a prime above a bound & E26, E369 & \textbf{open} in polynomial time & \lean{NumberTheory/E026}{E26}: $641\mid2^{32}+1$\\
\ref{p:root} & A rule for primitive roots & E449, E554 & \textbf{open} & --\\
\ref{p:cubic} & Residues of cubes and biquadrates & E792 & true for the residue $2$ & \lean{NumberTheory/E792}{E792}: rule for $2$, primes below $500$; $13$\\
\ref{p:poly} & Fermat's polygonal numbers & E394, E586 & true, Gauss, Cauchy & \lean{NumberTheory/E558}{E558}: four squares\\
\ref{p:figurate} & Figurate numbers, $\Theta=a+2n-2$ & E558 & false; \textbf{open} for tetrahedral numbers & \lean{NumberTheory/E558}{E558}: $35$ and $64$\\
\ref{p:gold} & $4n+2$ as two primes $4n+1$ & E566 & \textbf{open} & \lean{NumberTheory/E566}{E566}: Euler's table\\
\ref{p:eight} & $8n+3$ as $s^2+2p$ & E566 & \textbf{open} & \lean{NumberTheory/E566}{E566}: Euler's table\\
\ref{p:goldbach} & Goldbach's conjecture & E788 & \textbf{open} & --\\
\ref{p:stern} & $2a^2+p$; $8n+7$ & E788 & false, $5777$; $191$ & \lean{NumberTheory/E788}{E788}: $5777$, $5993$, $191$\\
\ref{p:fermat} & Fermat's last theorem & E272, E716 & true, Wiles 1995 & \lean{NumberTheory/E806Fermat}{E806}: multiples of $3$, $4$\\
\ref{p:powers} & Sums of like powers & E716 & false for $n=4,5$; \textbf{open} for $n\ge6$ & \lean{NumberTheory/E776}{E776}: counterexample for $n=4$; four biquadrates\\
\ref{p:nagell} & $x^2+7=2^\lambda$ & E683 & solved, Nagell & \lean{NumberTheory/E683}{E683}: every exponent, from lean-pool \cite{banwait}\\
\ref{p:quartic} & $x^4+kx^2y^2+y^4=\sq$ & E696, E755 & a method exists, if the 2026 proof of weak BSD stands & \lean{NumberTheory/E696}{E696}: $60$, $85$, $99$, $-15$, $-80$, $-143$\\
\ref{p:conc} & $A^2+B^2$, $A^2+NB^2$ both $\sq$ & E702 & a method exists, if the 2026 proof of weak BSD stands & \lean{NumberTheory/E702}{E702}: $47$, $83$, $93$ belong to the list, $64$, $81$ do not\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
& Question & Source & Today & In Lean\\
\midrule
\ref{p:congruent} & Every prime $p>2$, or $2p$, congruent & E806 & false, $73$ & \lean{NumberTheory/E806}{E806}: neither $73$ nor $146$; true below $73$\\
\ref{p:odd} & Odd perfect numbers & E798 & \textbf{open} & \lean{NumberTheory/E798}{E798}: even case\\
\ref{p:amicable} & Infinitely many amicable pairs; coprime pairs & E100, E152 & \textbf{open} & \lean{NumberTheory/E152}{E152}: $1184$, $1210$; \lean{NumberTheory/E798}{E798}: some pairs\\
\ref{p:penta} & Pentagonal numbers, divisor sums & E158, E175 & true, Euler & \lean{NumberTheory/E866}{E866}: the product; the recurrence for every $n$\\
\ref{p:func} & Functional equation of zeta & E352, E432 & true, Riemann 1859 & \lean{Analysis/E352Fractions}{E352}, \lean{Analysis/E352Odd}{\S20}: both laws, every real $n>0$\\
\ref{p:odd-zeta} & Sums $1+2^{-n}+\cdots$, $n$ odd & E352 & true, if the 2026 Lean proof stands & --\\
\ref{p:double} & Double sums $S(m,n)$ & E477 & true for $m+n$ odd; false for $m+n=8$, if the 2026 Lean proof stands & \lean{Analysis/E477Odd}{E477}: every odd $m+n$; and $m=n$\\
\ref{p:gamma} & Nature of $C=0.5772\ldots$ & E583 & \textbf{open} & --\\
\ref{p:lambert} & Nature of $\sum1/(2^n-1)$ & E565 & irrational; transcendence \textbf{open} & \lean{Analysis/E565}{E565}: irrational\\
\ref{p:gelfond} & Logarithms of rational numbers & E101 & true, Gelfond, Schneider 1934 & \lean{Analysis/E101Logarithms}{E101}: from their theorem, assumed\\
\ref{p:quadrature} & Quadrature of the circle & E102 & impossible, Lindemann 1882 & \lean{Geometry/E102Quadrature}{E102}: from his theorem, assumed\\
\ref{p:radicals} & Solution by radicals & E30, E282 & false from degree $5$ & \lean{NumberTheory/E282}{E282}: false for $x^5=4x-2$\\
\ref{p:fta} & Imaginary quantities are $a+bi$ & E590 & true for polynomials & \lean{Analysis/E590Imaginary}{E590}: for roots of real equations\\
\ref{p:circle} & Curves with circular arcs & E590 & false, Euler (E783) & \lean{Analysis/E783}{E783}: a sextic\\
\ref{p:log} & Curves with logarithmic arcs & E590 & false, All\'egret 1873 & \lean{Analysis/E590}{E590}: a sextic\\
\ref{p:poly3} & $S+H=A+2$ & E230 & true for convex solids & \lean{Geometry/E230Convex}{E230}: every convex solid\\
\ref{p:lunes} & Squarable lunes & E423 & solved: five & \lean{Geometry/E423}{E423}: the five; angles commensurable, from Gelfond--Schneider, assumed\\
\ref{p:knight} & Knight's tours of width $3$ & E309 & false, $3\times10$ & \lean{Combinatorics/E309}{E309}: the tour\\
\ref{p:officers} & Thirty-six officers, $n=4k+2$ & E530 & true for $n=6$, false from $n=10$ & \lean{Combinatorics/E530}{E530}: a square for $n=10$\\
\bottomrule
\end{tabular}
\end{center}

Eleven entries are open in whole or in part: the search for primes, a rule for primitive roots, tetrahedral numbers, the two conjectures of E566, Goldbach's conjecture, sums of like powers from the sixth on, odd perfect numbers, amicable pairs, and the nature of $C$ and of the constant of E565. The idoneal numbers, the two families of quartics, the values of zeta at odd integers and the double sums of E477 would have been on this list a few months ago. What he believed and could not prove about residues, sums of squares and divisor sums was right; what he inferred from a few low degrees or small cases was often wrong. His caution was uneven. He would not trust his observation on $8n+3$, for which no exception is known, yet he did not hesitate over the officers, called complete a table that lacks at least $29$ values, accepted B\'eguelin's rule, which fails at $35$, and sent Lagrange a theorem to which he had printed a counterexample nine years before. The notebooks show that he put this last one right.

\subsection*{Lean}
The files are built with Lean v4.36.0, Mathlib and, for a few theorems, the library lean-pool. None uses \texttt{sorry}, \texttt{native\_decide} or an axiom beyond the three standard ones, and continuous integration checks this. A proof there shows that the formal statement holds. That it renders Euler's sentence is a matter of reading, and each file quotes the sentence, with its page, and says what it leaves out. Not proved in Lean, among what this article claims: the ranks and searches, in particular that the list of Problem~\ref{p:conc} is right but for the five numbers named and that $89$, $233$ and $241$ are exceptions in Problem~\ref{p:congruent}, and the statuses taken from the literature, except where the table names the statement proved. For three problems the file assumes a classical theorem that Mathlib does not have: that of Gelfond and Schneider for Problems~\ref{p:gelfond} and~\ref{p:lunes}, that of Lindemann for Problem~\ref{p:quadrature}. The file for Problem~\ref{p:fermat} also gives the exponent $5$, on the assumption of Kummer's theorem. The 2026 Lean proofs on which Problems~\ref{p:idoneal}, \ref{p:quartic}, \ref{p:conc}, \ref{p:odd-zeta} and~\ref{p:double} depend are not ours, and we have not checked them.

\subsection*{Use of language models}
The transcriptions, the search, the computations and the text are the work of Claude (Anthropic), directed by the author. The author compared with the scans of the original printings $17$ of the passages quoted and, on the pages this article cites, $6$ further passages, $13$ statements taken up in the Lean files and the $27$ readings the transcriptions mark as doubtful, of which $12$ could not be settled and stay marked. The assistant compared nearly all the other quotations with the scans; no human has checked those. The references were looked up one by one in publishers' or library records. Many of the older ones, and several recent papers behind a paywall, were seen only through their records, reviews or abstracts; where that matters the text says so. The computations were done with PARI/GP through its Python interface and with short programs. The ranks for Problems~\ref{p:quartic} and~\ref{p:conc} come from PARI's \texttt{ellrank}, whose upper and lower bounds agreed in every case, and each displayed solution was checked in exact arithmetic. The search in Problem~\ref{p:double} used PARI's \texttt{lindep}; by itself it proves nothing.

\end{document}